\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=.97in,vmargin=.79in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs,graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{placeins}
\hypersetup{pdftitle={Ideal energy of the geodesic magnetic field and the first positive curl eigenvalue},pdfauthor={Mark Gladden - Astra 6.2}}
\title{Ideal energy of the geodesic magnetic field\\and the first positive curl eigenvalue}
\author{Mark Gladden - Astra 6.2\\{\small EQP.ai research laboratory}}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Vol}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\Sspace}{\mathcal S}
\newcommand{\Hel}{\mathcal H}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Diff}{\operatorname{Diff}_0}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nn}[1]{\lVert #1\rVert}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
On the unit tangent bundle of a closed negatively curved surface, equip each tangent circle with constant radius and use the Levi-Civita horizontal distribution. The geodesic field minimizes magnetic energy among all smooth ideal flux transports isotopic to the identity, even when the transports change volume. Such transports cannot lower even the integrated field strength. The energy minimizers are precisely the constant fibre rotations of the geodesic field. On each fixed geometry the energy Hessian on the closed ideal tangent controls the squared field norm perpendicular to the rotation direction. This gives a linear orbital estimate for incompressible ideal magnetohydrodynamics, but arbitrarily small initial velocities can rotate the field to its negative. With only helicity fixed, the minimum behaves differently. A curvature estimate excludes positive curl eigenvalues below the inverse fibre radius in every nonzero fibre character. On sufficiently large cyclic covers of a fixed primitive integral class, the first positive curl eigenspace is the real plane from the two conjugate deck characters nearest the trivial character. On each cover, prescribe the helicity of its lifted geodesic field. The ratio of the ideal minimum to the minimum at that helicity grows quadratically with the cover degree. A scalar Poisson equation gives the strictly negative quartic coefficient of the curl branch and the positive constant correction to the energy ratio.
\end{abstract}

\section{Two energy minima}
Consider the unit tangent bundle of a closed hyperbolic surface. A magnetic field on this three-manifold can point everywhere in the direction of the geodesic flow. Its integral curves project to geodesics and it is a force-free equilibrium. Repeating the surface in a long cyclic cover leaves this local description unchanged. The lifted geodesic field has energy and helicity proportional to the number of sheets. Yet on each cover a field matching the helicity of that lift can have energy tending to zero as the degree grows. Can a smooth motion of the fluid, with the magnetic flux frozen into it, attain any part of this reduction?

We answer this question for variable negative curvature as well. Write $M=T^1\Sigma$, where $\Sigma$ is closed, connected and oriented, with smooth Gaussian curvature $K$. Let $g_a$ be the metric for which the horizontal projection is an isometry and the unit tangent circles have circumference $2\pi a$, with $a>0$ fixed. The horizontal distribution is the Levi-Civita connection. Write $X$ for the geodesic vector field, $H$ for the horizontal lift of the perpendicular unit vector, and $\Vol$ for the volume of $M$. The answer has two parts.

\begin{itemize}
\item The field $X$ minimizes energy among its smooth ideal flux transports, including compressible ones in the identity isotopy class. For $K<0$ the only distinct minimizers are the constant fibre rotations of $X$. More is true on each fixed geometry. The Hessian on the $L^2$ closure of ideal variations has a positive lower bound in the field norm perpendicular to $H$, the tangent to the circle of minimizers (Theorem~\ref{th:gap}).
\item Let $\lambda_n^+$ be the first positive eigenvalue of curl on the bundle over the cyclic $n$-cover associated with a primitive integral class. The lifted geodesic field itself has curl eigenvalue $1/a$, independent of $n$. At its helicity, the ideal minimum divided by the helicity minimum is exactly $1/(a\lambda_n^+)$. For all sufficiently large $n$ the first eigenfield comes from one conjugate pair of deck characters. Its eigenvalue is of order $n^{-2}$, and the next coefficient has a definite sign (Theorem~\ref{th:cover} and Corollary~\ref{cor:ratio}).
\end{itemize}

The two conclusions concern different spaces of variations. On the ideal orbit, a long lifted field line cannot lose its net progress along the base. Infinitesimally, negative curvature controls a transverse displacement. Compactness of inverse curl then converts the resulting squares into a coercive estimate even though they do not control all derivatives of the displacement. For the helicity minimum one needs the full curl spectrum. Finding a low eigenvalue on functions on the base gives only a trial field. Jammes's character estimate rules out the nonconstant fibre modes. The remaining comparison is between deck characters of the base cover.

\paragraph{Relation to earlier results.}
The tangent-bundle frame and the geodesic field occur already in the kinematic dynamo calculation of Chicone and Latushkin~\cite{CL}. Here $X$ is the equilibrium \emph{magnetic} field. Helicity minimization and dynamically accessible energy variations are classical~\cite{Woltjer,AMP}; Gerner~\cite[Thm.~2.1]{Gerner} characterizes the minimizers at positive helicity by the first positive curl eigenspace. For a compact Sasakian three-manifold, Peralta-Salas and Slobodeanu~\cite[Thm.~2]{PS} show that the Reeb field minimizes energy on its volume-preserving orbit exactly when its curl eigenvalue is the first positive one. The geodesic flow at negative curvature is Anosov and is not isometric. The distinction matters: the present field remains an ideal minimizer when its eigenvalue is far above the first one. Freedman and He~\cite{FH} bound magnetic energy by field-line topology. Komendarczyk~\cite{weak} already proves an energy gap from the helicity minimum for linked fields, even after taking a weak closure of energy-decreasing transports. Here the gap is computed for the smooth orbit of a geodesic field; no weak-closure result is asserted. The mass bound is a specialization of Gromov's measured-foliation stretch inequality~\cite[\S\S3.D--3.E1]{Gromov}: the base projection and its composition with an ideal transport are homotopic, and the flux Jacobian cancels in the mass integral. Jensen then gives the convex bounds. Compare the map-energy inequality of Croke and Fathi~\cite{CF} and Knieper's stretch--mean-speed estimate for any invariant probability~\cite[Cor.~2.2 and proof of Lem.~2.4]{Knieper}. For the hyperbolic unit tangent bundle, Chanda and Fenley~\cite[Thms.~3.2--3.3]{ChF} use the same length-decreasing projection to show that lifted geodesic-flow lines minimize length. These bounds do not classify the attaining flux transports or identify the nullspace on the closed ideal tangent. Chern and Gross~\cite{CG} relate stationarity for flux energies to field-line geometry. Stationarity alone does not give a global minimum.

On the spectral side, the invariant component equation specializes Komendarczyk's formula for an invariant contact Beltrami form~\cite[Thm.~3.4, Cor.~3.5, (11)--(13)]{tight}; its first-order reconstruction here does not require the eigenform to be nowhere zero. Ghrist and Komendarczyk~\cite{GK} compare base and fibre scales in curl minimization. Heslin and Preston~\cite[Lem.~4.5]{HP} construct curl modes when the Killing field has constant curl coefficient. For the threshold itself, Jammes~\cite[Thm.~4.1, proof, (4.2)--(4.5)]{Jammes} bounds each torus character of a Hodge eigenspace. Since curl squared is the Hodge Laplacian on coexact one-forms~\cite[Lem.~2.3]{Bar}, his bound gives $|m|\le a|\lambda|$ for either sign of curl, without a curvature sign assumption. The curvature commutator below gives another proof under our hypotheses.

Perturbation of twisted scalar Laplacians on abelian covers is classical~\cite{KS}; the simple low band, its harmonic-norm Hessian and separation from other low modes are explicit in~\cite[\S3.1, Lems.~3.1--3.3]{MT}. Nonpositive quartic dispersion also occurs for scalar periodic elliptic operators~\cite[Prop.~3.2]{COV}. Here we identify the actual first curl eigenspace and evaluate the quartic coefficient of its pencil. With the classified ideal minimizers, this gives the two-term ratio of the two energies at the same helicity on each cover.

\section{Geometry and transport}
At $(x,v)\in T^1\Sigma$, let $\alpha,\beta$ evaluate the base projection along $v$ and its positive quarter turn, and let $\psi$ be the angular connection form, normalized to take the value one on the generator $V$ of the $2\pi$-periodic fibre rotation $R_\theta$. In this notation
\begin{align}
 d\alpha=\psi\wedge\beta,\qquad d\beta=-\psi\wedge\alpha,\qquad
 d\psi=-K\alpha\wedge\beta, \label{cartan}\\
 [V,X]=H,\qquad [X,H]=KV,\qquad [H,V]=X. \nonumber
\end{align}
Here $(X,H,V)$ is the dual frame and $K$ also denotes its pullback. Set $e=a\psi$. The metric, positive volume form (contact orientation), and total volume are
\[
 g_a=\alpha^2+\beta^2+e^2,\qquad
 \mu=a\alpha\wedge d\alpha=-\alpha\wedge\beta\wedge e,\qquad
 \Vol=2\pi a\,\mathrm{Area}(\Sigma).
\]
The frame fields preserve $\mu$, as follows from \eqref{cartan}. We identify vectors and covectors by $g_a$. In dimension three $C=\curl=*d$ on one-forms. Thus $CX=X/a$, $CH=H/a$ and $\iota_X\mu=a\,d\alpha$. The $L^2$ space $\E$ is the completion of smooth fields $B$ with $\iota_B\mu$ \emph{exact}, equivalently the coexact one-forms. Curl has a compact self-adjoint inverse on this space. Indeed $C^2$ is the Hodge Laplacian there, whose elliptic inverse followed by $C$ maps $L^2$ to $H^1$. Harmonic fields belong to the complementary part of the Hodge decomposition~\cite{Bar}, not to $\E$.

Define $E(B)=\nn B_2^2/2$ and $\Hel(B)=\ip{C^{-1}B}{B}$. Here and below $\nn{\cdot}_2$ is taken with the relevant Riemannian volume. The values at $X$ are $\Vol/2$ and $a\Vol$. Write $\Diff(M)$ for the smooth diffeomorphisms isotopic to the identity. A map $\Phi\in\Diff(M)$ transports the flux two-form by $(\Phi^{-1})^*$, so that, for $\Phi^*\mu=J\mu$,
\begin{equation}
 B_\Phi(\Phi(v))=J(v)^{-1}D\Phi_vX(v), \qquad J>0.
 \label{transport}
\end{equation}
This transformation preserves exactness and helicity: if $d\sigma=\iota_B\mu$, the integral $\int\sigma\wedge d\sigma$ does not depend on the primitive and is unchanged by pullback of both factors. This is why compressible and volume-preserving motions have the same helicity constraint, although they have different generator spaces.

\section{Ideal minimizers and their equality case}
\begin{theorem}\label{th:ideal}
If $K\le0$ then every $\Phi\in\Diff(M)$ satisfies
\begin{equation}
 \int_M|B_\Phi|\dd\mu\ge\Vol,\qquad
 \int_M F(|B_\Phi|)\dd\mu\ge \Vol F(1)
 \label{mass}
\end{equation}
for every continuous convex nondecreasing $F:[0,\infty)\to\R$. If $K<0$, equality for $F(s)=s^2/2$ occurs precisely for
\begin{equation}
 \Phi(v)=R_\theta(\varphi^{\tau(v)}v),\qquad
 \theta\in\R/2\pi\Z,\quad \tau\in C^\infty(M),\quad 1+X\tau>0,
 \label{minmaps}
\end{equation}
where $\varphi^t$ is geodesic flow. The corresponding fields are
$B_\theta=\cos\theta\,X-\sin\theta\,H$. The same equality classification holds for differentiable strictly convex nondecreasing $F$.
\end{theorem}
\begin{proof}
Lift the isotopy from the identity to the intermediate cover $T^1\widetilde\Sigma$ over the simply connected base. Its endpoint $\widetilde\Phi$ commutes with deck transformations. Let $P=\pi\widetilde\Phi$. By equivariance $d(Pv,\pi v)$ descends to the compact quotient, and is bounded by $D$. Each segment from $\pi v$ to $\pi\varphi^T v$ has distance $T$ by the Hadamard property. Thus the length of the projected image segment is at least $T-2D$. Projection does not increase length, and integrating in $v$ and using invariance under $\varphi^t$ gives
\[
 T\int_M|D\Phi X|\dd\mu\ \ge\ (T-2D)\Vol.
\]
Let $T$ tend to infinity. The mass integral on the left of \eqref{mass} equals $\int|D\Phi X|\dd\mu$ by \eqref{transport}. Jensen's inequality and monotonicity now give the second bound. The identity map attains both.

For rigidity, suppose $K<0$. For each lifted $v$ let $\xi$ be the forward ideal endpoint of its geodesic. Choose the Busemann function $b_\xi$ with gradient pointing toward $\xi$ and define
\[
 u(v)=b_\xi(Pv)-b_\xi(\pi v),\qquad
 p(v)=db_\xi(dP_v X)=1+Xu(v).
\]
For clarity, $b_\xi(y)-b_\xi(x)$ is the limit of $d(x,c(t))-d(y,c(t))$ along a ray ending at $\xi$. Its gradient in $y$ is the unit direction from $y$ to $\xi$; the rays to $\xi$ vary continuously in their initial point and endpoint in pinched negative curvature. These standard Hadamard facts are used only to differentiate in the flow direction, along which $\xi$ is constant~\cite[pp.~21--32]{BGS}. Additive deck constants cancel. The difference $u$ is bounded, continuous downstairs, and its flow derivative is bounded. Invariance and dominated difference quotients therefore give $\int p\dd\mu=\Vol$. No smoothness in a transverse endpoint parameter is needed.

Write $r=|D\Phi X|$ and $A_\perp$ for the component of $dP(X)$ perpendicular to $\nabla b_\xi$. With $v'=\widetilde\Phi(v)$ the vertical component of $D\widetilde\Phi X$ is measured by $e_{v'}$. Hence $r^2=p^2+|A_\perp|^2+e(D\Phi X)^2$ (the last expression descends). Since $\int J\dd\mu=\Vol$, completing the square gives
\begin{equation}
 E(B_\Phi)-\Vol/2=\frac12\int_M
 \frac{(p-J)^2+|A_\perp|^2+e(D\Phi X)^2}{J}\dd\mu .
 \label{cal}
\end{equation}
In particular equality forces $p=J>0$, $dP(X)=J\nabla b_\xi$, and horizontal lift of the image path. Along an original lifted orbit the projected image now traces a geodesic toward $\xi$. Its speed $J$ is bounded below on the compact quotient, so its arclength parameter runs from $-\infty$ to $+\infty$. The displacement bound $D$ compares the two lines also as $t\to-\infty$, giving the same backward endpoint as well as $\xi$. Two lines with both endpoints in common coincide in strictly negative curvature. The base point has advanced by
$\tau(v)=\ip{\exp_{\pi v}^{-1}(Pv)}{v}$ along that same geodesic. This expression is smooth by the Hadamard exponential map and is deck invariant.

Horizontality means that the image unit vector is parallel along the projected geodesic. Its angle from the oriented tangent of that geodesic is therefore constant along each orbit. This continuous circle-valued function is constant on $M$ by ergodicity of geodesic flow for the full-support Liouville measure in strictly negative curvature~\cite{Hopf}. The advancing speed is $1+X\tau=J>0$. This proves the asserted form of $\Phi$.

Conversely the map $T_\tau(v)=\varphi^{\tau(v)}v$ is a smooth diffeomorphism. Indeed it acts on each orbit by an increasing degree-one reparametrization (proper on a nonperiodic orbit, since $\tau$ is bounded), and the derivative is an invertible rank-one perturbation of $D\varphi^{\tau(v)}$. More precisely $J_{T_\tau}=1+X\tau$ and $DT_\tau X=(1+X\tau)X\circ T_\tau$. The same argument along $s\tau$, $0\le s\le1$, gives an isotopy. Such a shift fixes the flux. Rotation is an isometry and sends $X$ to the indicated $B_\theta$, as is seen by expressing $v$ in the rotated frame. Finally equality in \eqref{mass} for a strictly convex nondecreasing law forces equality in Jensen and in the mass bound, since the law is strictly increasing above one. Hence $|B_\Phi|=1$ and \eqref{cal} applies.
\end{proof}

For a differentiable convex nondecreasing $F$, the same proof gives an exact expression for the excess over $\Vol F(1)$. With $D_F(s,1)=F(s)-F(1)-F'(1)(s-1)$ it is
\[
 \int_M J D_F(r/J,1)\dd\mu+F'(1)\int_M(r-p)\dd\mu .
\]
The two nonnegative terms distinguish the cost of varying strength from the loss of forward progress. A closed one-form calibrating $X$ with value one is impossible: wedging such a form with the exact flux $a\,d\alpha$ would integrate to both zero and $\Vol$.

\section{Coercivity on the closed ideal tangent}
Let $D\zeta$ be the derivative of \eqref{transport} at the identity along a vector field $\zeta$. Taking the negative Lie derivative of the closed flux form gives $D\zeta=C(\zeta\times X)$. Define
\begin{equation}
 \Sspace=\overline{D(\Gamma^\infty(TM))}^{L^2}\subset\E,\qquad
 Q(b)=\nn b_2^2-a^{-1}\ip{C^{-1}b}{b}.
 \label{Q}
\end{equation}
Here $\Gamma^\infty(TM)$ denotes smooth vector fields on $M$. The generators need not be divergence free, but their variations have exact flux. This closure of tangent vectors need not contain the secants of the nonlinear orbit. The exact identity
\begin{equation}
 \Hel(X+b)=\Hel(X) \quad\Longrightarrow\quad
 E(X+b)-E(X)=\tfrac12 Q(b) \label{sec}
\end{equation}
follows by expanding both quadratics and using $C^{-1}X=aX$. In particular $Q(D\zeta)$ is the second derivative of energy on an ideal curve with tangent $D\zeta$. The operator defining $Q$ on $\E$ is bounded; we do not assume it preserves $\Sspace$.

\begin{lemma}\label{lem:squares}
For $\zeta=fX+gH+hV$ one has
\begin{align}
 D\zeta &=-(Hg+Vh)X+(Xg-h)H+(Xh+Kg)V,\label{flux}\\
 Q(D\zeta)&=\int_M\left\{(Hg+Vh)^2+(Xg)^2-Kg^2
                      +a^2(Xh+Kg)^2\right\}\dd\mu .\label{squares}
\end{align}
\end{lemma}
\begin{proof}
For the contact orientation $(\zeta\times X)^\flat=-ah\beta+ge$. Either differentiating with \eqref{cartan} or using $D\zeta=[X,\zeta]-(\operatorname{div}\zeta)X$ gives \eqref{flux}; each frame vector has zero divergence. The difference of the potentials $C^{-1}D\zeta$ and $\zeta\times X$ is closed and orthogonal to the coexact field $D\zeta$. In $|D\zeta|^2-a^{-1}(\zeta\times X)\cdot D\zeta$, the terms involving the $H$ and potential cross components reduce to $(Xg)^2-Kg^2-X(gh)$. The last derivative integrates to zero. This proves \eqref{squares}.
\end{proof}

\begin{theorem}[Fixed-geometry gap]\label{th:gap}
Let $K<0$ and fix $(\Sigma,g_\Sigma,a)$. There exists $\gamma>0$ such that
\[
 Q(b)\ge\gamma\,\dist_{L^2}(b,\R H)^2\qquad (b\in\Sspace).
\]
The nullspace of the restricted form is precisely $\R H$.
\end{theorem}
\begin{proof}
The form is nonnegative on $\Sspace$ by \eqref{squares} and continuity. Moreover $D(-V)=H$ and $C^{-1}H=aH$, so the bilinear form vanishes on $(H,b)$ for every $b\in\E$. If the conclusion failed we could take unit $b_j\in\Sspace$ orthogonal to $H$ with $Q(b_j)\to0$. Approximate each in $L^2$ by a smooth $D\zeta_j$, project off $H$ by adding a constant multiple of $V$ to the generator, and normalize. The error can be chosen tending to zero and $Q$ is continuous on bounded sets. We may thus use smooth $b_j=D(f_jX+g_jH+h_jV)$ with the same normalization.

Compactness of the base gives $-K\ge\kappa_0>0$. Each of
\[
 g_j,\quad Xg_j,\quad Hg_j+Vh_j,\quad Xh_j+Kg_j
\]
tends to zero in $L^2$ by \eqref{squares}. In particular $Xh_j\to0$ in $L^2$ and $b_j+h_jH\to0$ in $L^2$ by \eqref{flux}. Thus the scalar sequence $h_j$ is bounded in $L^2$. Along a subsequence it has a weak limit $h$. Distributionally $Hg_j\to0$, so $Vh_j=(Hg_j+Vh_j)-Hg_j\to0$ in distributions as well. We obtain $Xh=Vh=0$ and $Hh=[V,X]h=0$ distributionally. A distribution with zero derivatives in a smooth spanning frame has zero weak differential and is constant on a connected manifold. Finally
\[
 0=\ip{b_j}{H}=\int_M(Xg_j-h_j)\dd\mu=-\int_M h_j\dd\mu.
\]
The limit is zero and hence $b_j\rightharpoonup0$ along this subsequence. Compactness of $C^{-1}$ implies $C^{-1}b_j\to0$ strongly, giving $Q(b_j)\to1$ by \eqref{Q}, a contradiction. No gap for the generator of the geodesic flow is needed.
\end{proof}

This constant depends on the geometry. Let $\phi$ be a mean-zero base eigenfunction of the nonnegative Laplacian $L=d^*d$, with eigenvalue $\kappa>0$. Take $\zeta=\phi V$, a divergence-free displacement. Then $D\zeta=-\phi H+(X\phi)V$ is orthogonal to $H$. Averaging the squared directional derivative over each unit circle gives $\nn{X\phi}_2^2=(\kappa/2)\nn{\phi}_2^2$. Thus
\begin{equation}
 \frac{Q(D\zeta)}{\nn{D\zeta}_2^2}=\frac{a^2\kappa}{2+a^2\kappa}.
 \label{nou}
\end{equation}
On the cyclic covers below the first positive base eigenvalue tends to zero. Indeed an integral height $q$ on the infinite cyclic cover with bounded gradient gives the trial function $e^{2\pi i q/n}$ on the $n$-cover. For $n>1$ deck averaging makes its integral zero, and its Rayleigh quotient is $O(n^{-2})$. Consequently no positive $\gamma$ works simultaneously on this family. The sign of the base curvature also matters: on a round base of $K=1$ the displacement $H$ gives $Q(DH)=(a^2-1)\Vol$, negative if $a<1$.

\section{Linear estimates and phase drift}
On the same closed three-manifold the nonlinear incompressible ideal MHD equations, in Lorentz-force form with density one, are
\[
 u_t+\nabla_u u=(CB)\times B-\nabla p,\qquad
 B_t=C(u\times B),\qquad \operatorname{div}u=\operatorname{div}B=0 .
\]
Write $\mathbb P$ for orthogonal projection to divergence-free fields. Linearizing at $(0,X)$ gives
\begin{equation}
 b_t=Du,\qquad u_t=\mathbb P\big[(Cb-a^{-1}b)\times X\big]. \label{linear}
\end{equation}

\begin{corollary}\label{cor:linear}
On a fixed geometry with $K<0$, let $(u,b)$ be a smooth solution of \eqref{linear} with divergence-free $u(0)$ and $b(0)\in\Sspace$. Throughout its interval of existence,
\[
 \nn{u(t)}_2^2+\gamma\,\dist_{L^2}(b(t),\R H)^2
 \le \nn{u(0)}_2^2+Q(b(0)).
\]
The same statement holds on rotation of the equilibrium and of the tangent space.
\end{corollary}
\begin{proof}
Since $b(t)-b(0)$ is the integral of $Du$, it lies in $\Sspace$. Using self-adjointness of curl, the magnetic part of the derivative of $(\nn u_2^2+Q(b))/2$ is $\ip{Cb-a^{-1}b}{u\times X}$. The kinetic part is its negative, since $u$ is divergence free. Apply Theorem~\ref{th:gap}. Rotation preserves the metric, volume and evolution equations.
\end{proof}

There is a reason to exclude the phase in this estimate. For every constant $\omega$ the fields
\begin{equation}
 u(t)=\omega V,\qquad B(t)=\cos(\omega t)X-\sin(\omega t)H \label{drift}
\end{equation}
solve the full nonlinear equations with constant pressure. The fibres rotate isometrically and $|V|=a$ is constant, so $\nabla_V V=-\nabla |V|^2/2=0$. The field $B(t)$ is a curl eigenfield of eigenvalue $1/a$ and has no Lorentz force. Directly, $[B,\omega V]=-\omega(\sin(\omega t)X+\cos(\omega t)H)=B_t$, which is the induction equation here. The initial magnetic field is exactly $X$ and $\nn{u(0)}_2=|\omega|a\sqrt{\Vol}$. For $\omega\ne0$, at $t=\pi/|\omega|$ the field is $-X$ and $\nn{B(t)-X}_2=2\sqrt{\Vol}$. Thus fixed-phase Lyapunov stability in the velocity--field $L^2$ norm is false. This solution stays on the minimizer circle: its distance from $X$ measures phase drift, not departure from the orbit (Figure~\ref{fig:orbit}).
\begin{figure}[!htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/orbit.pdf}
\caption{Exact symmetry drift in \eqref{drift}. In the coefficient plane of $X,H$, increasing phase moves clockwise along the circle (left). The distance to the initial field is $2\sqrt{\Vol}\,|\sin(\omega t/2)|$ (right); the distance to the circle is zero throughout. This single solution does not establish nonlinear orbital stability.}\label{fig:orbit}
\end{figure}

For any smooth ideal solution whose magnetic field remains in the flux orbit of $X$, mass control also gives
\[
 \tfrac12\nn u_2^2+\tfrac12\nn{|B|-1}_2^2
 \le E_{\rm total}(0)-\Vol/2 .
\]
Indeed $\int|B|\dd\mu\ge\Vol$ and total energy is conserved. This concerns strength, not direction. Nor can Theorem~\ref{th:gap} be applied to every same-helicity secant in \eqref{sec}: $\ip{X}{D\zeta}=0$ by integration by parts, whereas $\ip{X}{B_\theta-X}=\Vol(\cos\theta-1)$. The argument does not establish nonlinear orbital stability.

\section{Which curl modes can lie below the fibre scale?}
The action by $R_\theta$ commutes with $C$. After complexification each nonzero curl eigenspace is smooth and finite dimensional and splits into characters $m\in\Z$ of this action. The character condition is imposed on the \emph{whole form}, not independently on each coefficient. For $\eta=f\alpha+g\beta+he$ satisfying $\mathcal L_V\eta=im\eta$ one has
\begin{equation}
 Vf-g=imf,\qquad Vg+f=img,\qquad Vh=imh .\label{char}
\end{equation}
Thus the constant-coefficient horizontal fields $X,H$ do not belong to the invariant character.

\begin{theorem}[Fibre exclusion and the first root]\label{th:excl}
If $K\le0$, a nonzero fibre character $m$ has no positive curl eigenvalue in $(0,|m|/a)$. For $K<0$ put $w=-aK$ and order the eigenvalues of the scalar operator
\[
 P(\lambda)=L-\lambda w-\lambda^2\quad\text{on }\Sigma
\]
as $\nu_0(\lambda)\le\nu_1(\lambda)\le\cdots$, with multiplicity. If $r_1$ is the unique positive root of $\nu_1$, the first positive curl eigenvalue on $M$ is
\begin{equation}
 \lambda^+(M)=\min\{a^{-1},r_1\}. \label{first}
\end{equation}
All positive eigenspaces below $1/a$ are obtained from the scalar pencil, including multiplicities.
\end{theorem}
\begin{proof}
In the coframe $(\alpha,\beta,e)$ use \eqref{cartan} and the negative coframe orientation to obtain
\[
 C\eta=\big((f+Vg)/a-Hh\big)\alpha
       +\big((g-Vf)/a+Xh\big)\beta
       +(Hf-Xg+aKh)e .
\]
Setting this to $\lambda\eta$ and using \eqref{char} gives
\[
 \lambda f=(im/a)g-Hh,\qquad \lambda g=-(im/a)f+Xh .
\]
For $D_\lambda=\lambda^2-m^2/a^2\ne0$ it follows that
\[
 D_\lambda f=-\lambda Hh+(im/a)Xh,\qquad
 D_\lambda g=(im/a)Hh+\lambda Xh.
\]
In particular $h$ cannot be identically zero for a nonzero eigenform away from resonance. The third equation, after multiplication by $D_\lambda$, has commutator term $(im/a)[H,X]h=m^2Kh/a$. It combines with $aKD_\lambda h$ to give $aK\lambda^2h$. For $\lambda>0$ this leaves
\begin{equation}
 (-X^2-H^2)h=\big(\lambda^2-aK\lambda-m^2/a^2\big)h. \label{reduce}
\end{equation}
No division at a resonance is needed.

For $m\ne0$ the commutator gives the curvature estimate used in the raising and lowering operators of surface geodesic flow~\cite[Appendix B]{PSU}. With the complex inner product linear in its second argument, $\sigma=\operatorname{sgn}(m)$, integration by parts of the cross term gives
\begin{align*}
 0\le \nn{Xh+i\sigma Hh}_2^2
 &=\nn{Xh}_2^2+\nn{Hh}_2^2-i\sigma\ip h{[X,H]h}\\
 &=\nn{Xh}_2^2+\nn{Hh}_2^2+|m|\int_M K|h|^2\dd\mu .
\end{align*}
Pair \eqref{reduce} with $h$. If $0<\lambda<|m|/a$, the result requires
\[
 0\ \ge\ (|m|-a\lambda)\int_M(-K)|h|^2\dd\mu
     +(m^2/a^2-\lambda^2)\nn h_2^2>0 ,
\]
a contradiction. This excludes the whole eigenspace in that character, not merely a prescribed ansatz.

For $m=0$ the coefficient $h$ descends to $\Sigma$. On base functions $-X^2-H^2=L$, since the lifted tangent and its perpendicular are parallel in the horizontal directions and trace the base Hessian. Define $d^c v=-(Hv)\alpha+(Xv)\beta$ on base functions. For $\lambda>0$, the reconstruction identifies $\ker P(\lambda)$ with the fibre-invariant curl eigenspace of eigenvalue $\lambda$ via
\begin{equation}
 v\longmapsto d^c v+\lambda v e,\qquad \lambda>0. \label{recon}
\end{equation}
Indeed \eqref{cartan} gives $C(ve)=d^c v+aKve$ and $C(d^c v)=(Lv)e$. Conversely the horizontal equations determine both horizontal coefficients from the vertical one and give exactly \eqref{recon} with $v=h/\lambda$.

Every eigenform with nonzero $\lambda$ is coexact: $\eta=\lambda^{-1}*d\eta=\lambda^{-1}d^*(*\eta)$. Thus reconstruction introduces neither a harmonic field nor a flux class outside $\E$. At $\lambda=0$ the scalar ground state is the simple constant and $\nu_1(0)>0$. Every $\nu_j$ is continuous and strictly decreases to $-\infty$ on $[0,\infty)$ by min--max, since $w>0$ on the compact base. The ground-state zero at zero is not a positive eigenfield. The first positive scalar root is $r_1$, and $1/a$ is an actual eigenvalue from $X,H$. Together with the character exclusion this proves \eqref{first}.
\end{proof}

A useful threshold can be read off without solving a nonlinear pencil. The field $X$ belongs to the first positive curl eigenspace exactly when the second eigenvalue (indices start at zero) of $L+K$ is at least $a^{-2}$, since $P(1/a)=L+K-a^{-2}$. For $K=-1$ a Laplace eigenvalue $\kappa>0$ gives a scalar curl root $(\sqrt{a^2+4\kappa}-a)/2$. In that case the threshold for $X$ is $\kappa_1\ge1+a^{-2}$. The ideal conclusions of Theorems~\ref{th:ideal} and~\ref{th:gap} do not require this inequality.

\section{The first eigenvalue on large cyclic covers}
Let $\theta$ be the harmonic representative of a primitive integral cohomology class on $\Sigma$. Its periods generate $\Z$, not $2\pi\Z$. Let $\Sigma_n$ be the connected cyclic $n$-cover obtained by reducing that period homomorphism modulo $n$. Write $M_n=T^1\Sigma_n$ and retain the same $a$ and pulled-back base metric. Write $X_n$ for the lifted geodesic field. Then $\Vol_n=n\Vol$ and each $M_n$ is locally isometric to $M$; the injectivity radius does not decrease. There are two different circle parameters in the calculation. The integer $m$ of Theorem~\ref{th:excl} measures rotation inside \emph{one tangent fibre}. The phases $t_k=2\pi k/n$ distinguish \emph{sheets of the base cover} after the fibre exclusion is made.

\begin{theorem}\label{th:cover}
Suppose $K<0$. Fix the base metric, $a>0$, and the primitive class as $n$ varies. Set $A=\operatorname{Area}(\Sigma)$, $T=\int_\Sigma(-K)\dd A$, $W=aT=\int_\Sigma w\dd A$, and $I=\int_\Sigma|\theta|^2\dd A$. For all sufficiently large $n$ the first positive curl eigenvalue on $M_n$ has real multiplicity two and is $\lambda_n^+=\lambda(2\pi/n)$. Here $\lambda(t)$ is a real-analytic even function near zero with expansion
\begin{align}
 \lambda(t)&=ct^2+d_4t^4+O(t^6),\qquad c=I/W,\label{exp}\\
 Lf_2&=cw-|\theta|^2,\qquad \int_\Sigma f_2\dd A=0,\qquad
 d_4=-\frac{\nn{df_2}_2^2+c^2A}{W}<0 .\label{quart}
\end{align}
The real eigenspace is obtained by taking real and imaginary parts in the deck character $k=1$.
\end{theorem}
\begin{proof}
On the infinite cyclic cover the pullback of $\theta$ is $dq$ for a smooth height satisfying $q(\delta x)=q(x)+1$ for a deck generator $\delta$. In character $t_k$ a scalar function has the form $e^{it_kq}f$ with $f$ pulled back from $\Sigma$. In this gauge the operator $L$ becomes
\begin{equation}
 L_t=(d+it\theta)^*(d+it\theta)=L-2it\ip{\theta}{d\,\cdot}+t^2|\theta|^2.
 \label{twisted}
\end{equation}
We used $d^*\theta=0$. For fixed $\lambda$, the scalar pencil on $\Sigma_n$ is the direct sum, over the $n$ deck characters, of $P_{t_k}(\lambda)=L_{t_k}-\lambda w-\lambda^2$. Its positive roots give exactly the fibre-invariant curl modes, not the full curl spectrum a priori. Parameters differing by $2\pi$ give unitarily equivalent operators via the single-valued gauge for the integral class.

First examine $t$ near zero. As operators $H^2(\Sigma)\to L^2(\Sigma)$ the coefficients are analytic in $(t,\lambda)$. At $(0,0)$ the constant eigenfunction is simple and isolated. For specificity, on a circle enclosing only zero in the resolvent plane, the inverse is analytic by the Neumann series for the differential perturbation times the unperturbed resolvent. The contour spectral projection therefore has rank one nearby, gives an analytic eigenfunction with mean one, and yields an analytic eigenvalue $\nu(t,\lambda)$ real at real arguments. Its $\lambda$ derivative at zero is $-W/A$. The implicit function theorem now gives a unique branch $\nu(t,\lambda(t))=0$. Complex conjugation and uniqueness make $\lambda$ even. Normalize $f_t$ by $\int f_t\dd A=A$. The first-order equation, since $L'_0 1=0$, gives $f'_0=0$. Write $f_t=1+t^2 f_2+t^3 f_3+O(t^4)$. The second-order equation is exactly $Lf_2=cw-|\theta|^2$, with reality and uniqueness from the zero mean. Integrating gives $c=I/W>0$.

At order four integrate $P_t(\lambda(t))f_t=0$. All terms of the form $Lf_j$ have zero mean, as does $\ip{\theta}{df_3}$ by coclosedness. The remaining terms are
\[
 d_4W=\int_\Sigma (|\theta|^2-cw)f_2\dd A-c^2 A
      =-\nn{df_2}_2^2-c^2A .
\]
This proves \eqref{exp}--\eqref{quart}. Even if the Poisson correction vanishes the second term is strictly negative. The local calculation only needs $W>0$ and a simple scalar zero; the global selection that follows uses $w>0$.

For $t\notin2\pi\Z$, $L_t$ has positive ground eigenvalue. A nonzero zero mode would be parallel for $d+it\theta$, hence nowhere zero and of trivial holonomy; primitivity forces $e^{it}=1$. On any closed part of the character circle disjoint from zero this ground eigenvalue has a common lower bound $\delta>0$ by continuity of the forms on the compact base. Thus for small $\lambda\ge0$ no root is possible there, since the bounded perturbation has norm at most $\lambda\nn w_\infty+\lambda^2$. Near $t=0$ the second eigenvalue of $L_t$ is uniformly separated from zero by continuity and simplicity at zero. The same norm estimate excludes \emph{every} excited scalar band there for small $\lambda$. At $t=0$ itself the ground root zero gives no positive field, and the other roots start at $r_1>0$.

The only competitors tending to zero are now on the single analytic branch. Because $\lambda'(t)=2ct+O(t^3)>0$ for small $t>0$, its smallest available positive value occurs precisely at the two residues $k=\pm1$ for large $n$. It lies below $1/a$, so Theorem~\ref{th:excl} on $\Sigma_n$ excludes all remaining non-invariant fibre modes, including horizontal modes. The two simple complex ground eigenspaces are distinct conjugates. Reconstruction \eqref{recon} is injective at their positive root, so together they give a real plane and no more. The proof does not provide a numerical threshold $n_0$ for firstness on every $n\ge n_0$.
\end{proof}

\begin{corollary}[Energy ratio]\label{cor:ratio}
Let $E_{{\rm id},n}$ be the minimum on the smooth identity flux orbit of $X_n$, and $E_{{\rm hel},n}$ the minimum over $\E(M_n)$ at helicity $a\Vol_n$. Then
\begin{align}
 E_{{\rm id},n}&=\Vol_n/2,\qquad
 E_{{\rm hel},n}=\tfrac12 a\lambda_n^+\Vol_n,\qquad
 E_{{\rm id},n}/E_{{\rm hel},n}=1/(a\lambda_n^+),\label{exactratio}\\
 \frac{E_{{\rm id},n}}{E_{{\rm hel},n}}&=
 \frac{n^2 T}{4\pi^2 I}+\frac{A}{a^2 T}
       +\frac{T\nn{df_2}_2^2}{I^2}+O(n^{-2}) .\label{ratio}
\end{align}
The identities in \eqref{exactratio} hold for every finite cover degree $n$ in this family. The explicit branch identification in Theorem~\ref{th:cover} and expansion \eqref{ratio} are asymptotic in $n$.
\end{corollary}
\begin{proof}
Expand $B$ in an orthonormal curl eigenbasis on $\E$. The largest eigenvalue of $C^{-1}$ is $1/\lambda_n^+$: negative curl modes subtract from helicity. Hence $\Hel(B)\le\nn B_2^2/\lambda_n^+$ with equality exactly on the first positive eigenspace. A real field there can be rescaled to attain any specified positive helicity. Combine this observation with Theorem~\ref{th:ideal} and expand the reciprocal of \eqref{exp} at $2\pi/n$. Its constant term is $-d_4/(ac^2)$, which is the sum of the two positive or nonnegative contributions in \eqref{ratio}.
\end{proof}

In particular the ideal minimum is of order $n$, the helicity minimum of order $1/n$, and their difference divided by $\Vol_n$ tends to $1/2$. The leading coefficient in \eqref{ratio} is independent of $a$ and is unchanged by conformal changes of the base that preserve the hypotheses. Indeed $T=-2\pi\chi(\Sigma)$ and in dimension two the Hodge star on one-forms is conformally invariant, preserving the harmonic representative and its squared norm $I$. In contrast, the next term contains $A$ and the metric Poisson problem. Since $cw=I(-K)/T$, the latter problem itself is independent of $a$. No finite-cover conformal invariance is asserted.

\paragraph{A constant-curvature check.}
When $K=-1$ the ground eigenvalue $\kappa(t)$ of the scalar $L_t$ yields the exact expression $\lambda(t)=(\sqrt{a^2+4\kappa(t)}-a)/2$ near zero. The nonlinear term in this square root is already negative even without the $f_2$ correction. One can also keep a fixed hyperbolic base and send $a$ to zero: any fixed positive base eigenvalue gives a bounded root, so $1/(a\lambda^+)$ diverges. That example collapses fibres, unlike the cyclic covers. Figure~\ref{fig:minima} shows how the two exact minima depend on the base spectral gap when $a=1$.
\begin{figure}[!htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/minima.pdf}
\caption{Two energy minima at $K=-1$, $a=1$ and helicity $\Vol$. In units of $\Vol/2$ the ideal minimum is one; the helicity minimum is
$\min\{1,(\sqrt{1+4\kappa_1}-1)/2\}$. The scalar root determines the latter below $\kappa_1=2$, and the geodesic field also minimizes at fixed helicity at and above the threshold. This is the exact dependence on the spectral parameter, not measured eigenvalues for a sequence of surfaces. The open endpoint is a limit.}\label{fig:minima}
\end{figure}

\section{Small fields with prescribed helicity}
The minimizing eigenspace on a large cyclic cover has representatives uniformly small in amplitude despite the growing target helicity. In the notation of Theorem~\ref{th:cover} put $t=2\pi/n$, $F_t=e^{itq}f_t$, and $\eta_t=d^c F_t+\lambda(t)F_t e$. Elliptic regularity applied to the normalized eigenfunction in the proof (or the same resolvent argument at higher Sobolev orders) gives $f_t=1+O(t^2)$ in every fixed $C^k$ norm on the base. Thus $\nn{\eta_t}_\infty=O(t)$. After removal of the unit phase the leading horizontal part is $it\,{*_\Sigma}\theta$. The next horizontal coefficient is the real form $*_\Sigma df_2$, so its Hermitian cross term with the imaginary leading coefficient has zero real part. The vertical term contributes only at order $t^4$ in the squared norm. Fibre integration gives
\[
 \nn{\eta_t}_2^2=2\pi a n\big(t^2 I+O(t^4)\big).
\]
For $n>2$ the character and its conjugate are orthogonal by deck averaging, so $\nn{\Re\eta_t}_2^2=\nn{\eta_t}_2^2/2$. The real eigenfield $Y_n=s_n(\Re\eta_t)^\sharp$ with $s_n^2=a\Vol_n\lambda(t)/\nn{\Re\eta_t}_2^2$ has $\Hel(Y_n)=a\Vol_n$ and $s_n^2\to 2A/T$. In particular $\nn{Y_n}_\infty=O(n^{-1})$; the result concerns smooth fields, not concentrations.

For $E_p(B)=\int|B|^p\dd\mu/p$ with $p\ge1$, the ideal minimum is $\Vol_n/p$ while $E_p(Y_n)=O(n^{1-p})$. More generally, \eqref{mass} is attained at $X_n$ for each convex nondecreasing $F$, and if also $F(0)=0$ the comparison density $\Vol_n^{-1}\int F(|Y_n|)\dd\mu$ tends to zero by continuity. This is a trial comparison, not an identification of the helicity minimizers for nonquadratic $F$. Even the quadratic gap has a limited robustness: if a different functional lies between $(1-\epsilon)E$ and $(1+\epsilon)E$ on the same flux fields for $0<\epsilon<1$, taking infima bounds the new ratio below by $(1-\epsilon)/(1+\epsilon)$ times \eqref{exactratio}. This comparison does not make $X_n$ an equilibrium of the changed functional.

\section{Directions excluded by ideal accessibility}
The fact that the geodesic flow has no smooth first integrals other than constants does not make ideal variations dense. The annihilator can be described in distributional terms:
\begin{equation}
 \Sspace^\perp=\{U\in\E: CU=fX,\quad f\in H^{-1}(M),\ Xf=0\} .
 \label{ann}
\end{equation}
Here the perpendicular complement is inside $\E$. Testing against arbitrary smooth $\zeta$ gives $\ip{U}{C(\zeta\times X)}=0$ precisely when $X\times CU=0$ as a distribution. Since $X$ is smooth and unit, this means $CU=fX$. Taking divergence gives $Xf=0$. These steps reverse, proving \eqref{ann}; they would not give the same condition if only solenoidal generators were allowed. If $U$ is smooth, $f$ is constant by ergodicity and $U$ is a multiple of $X$. In $L^2$ the conclusion is different. Paternain, Salo and Uhlmann~\cite[Theorem 1.3]{PSU} construct $H^{-1}$ invariant distributions with arbitrary smooth zeroth fibre coefficient on an Anosov manifold. This supplies infinitely many linearly independent $f$. Requiring $fX$ to annihilate the finite-dimensional harmonic space leaves an infinite-dimensional subspace; divergence already vanishes. Hodge inversion then yields $C^{-1}(fX)\in\E\cap L^2$ (order $-1$ on the coexact summand) and this map is injective. This applies a known invariant-distribution theorem, not an existence claim for new regular invariants of the nonlinear equations.

There is a count specifically for downhill directions of $Q$. Let $N_-(n)$ count eigenvalues in $(0,1/a)$ on $M_n$, with real multiplicity. Their span is strictly $Q$-negative whereas $\Sspace$ is $Q$-nonnegative. Its projection onto $\Sspace^\perp$ is injective. Its image is orthogonal to $X_n$, since $X_n\in\Sspace^\perp$ has curl eigenvalue $1/a$. Hence the orthogonal complement has dimension at least $1+N_-(n)$. Choose $\delta\in(0,\pi)$ so that $0<\lambda(t)<1/a$ for $0<t<\delta$. Each pair of characters $\pm k$ with $0<2\pi k/n<\delta$ yields two independent real directions. Therefore $N_-(n)\ge2\#\{k\in\mathbb N:0<2\pi k/n<\delta\}$, which grows at least linearly with $n$. This does not identify nonlinear invariants with these directions as gradients.

It would be incorrect even to replace $\Sspace$ by all horizontal fields in the positivity statement. On a hyperbolic base with $L\phi=\kappa\phi$, $\kappa>0$, let $b=(d^c\phi)^\sharp$. By \eqref{recon} and its component identities the form $(a/\kappa)d^c\phi+\phi e$ is a curl potential for $b$. Thus $\Hel(b)=(a/\kappa)\nn b_2^2$. Whenever $\kappa<1$, as on large covers, this horizontal direction has negative $Q$.

\section{A compact-surface numerical check}
For an example take a regular hyperbolic octagon of angle $\pi/4$ with opposite sides identified, giving a closed genus-two surface of area $4\pi$. Use the primitive period vector $(1,0,0,0)$ for the opposite-side pairings and $a=1$. Besides the hyperbolic metric $g_H$, consider $e^{2s}g_H$ with a smooth radial bump in Klein disk coordinates,
\[
 s(r)=\epsilon\exp\!\left(1-\frac1{1-4r^2}\right)\quad (r<1/2),
 \qquad s(r)=0\quad(r\ge1/2).
\]
It vanishes near the sides. At $\epsilon=0.02$ the perturbed curvature remains negative. For example put $z=4r^2$ and $s_z=\partial_z s$. For $\Delta_H=\operatorname{div}_{g_H}\nabla$ (the opposite sign to $L$), the radial Klein formula gives
$\Delta_Hs=8(1-r^2)\{(2-3r^2)s_z+2z(1-r^2)s_{zz}\}$. Here $|s_z|\le4\epsilon/e$ and $s_{zz}<0$ only for $z<1/2$, with $-s_{zz}\le27\epsilon/16$ there. The latter bound follows by writing $v=(1-z)^{-1}\in[1,2]$: $-s_{zz}=\epsilon e^{1-v}v^3(2-v)$ and $v^3(2-v)\le27/16$. Thus $1+\Delta_H s\ge1-8\epsilon(8/e+27/16)>0$; $K'=e^{-2s}(-1-\Delta_Hs)<0$.

Table~\ref{tab:mesh} compares two estimates obtained with piecewise-linear finite elements. Opposite-side nodal values are paired with the specified deck phases. The harmonic energy gives $c$, a Poisson solve with one nodal value pinned gives the quartic coefficient in \eqref{quart}, and a twisted ground root gives a separate finite-character estimate $(\lambda(t)-ct^2)/t^4$. The pin differs from the continuum mean-zero choice only by an additive constant, which leaves the Dirichlet energy unchanged. Both metrics have $W=4\pi$ in the continuum. At $N=24$ the common discrete harmonic energy is divided by $W=12.565438$ and $12.565321$, respectively, accounting for the last-digit difference in $c$. Figure~\ref{fig:octagon} places the signed quartic estimates beside the finite-character comparison. The two discrete pencils (phase gluing and discretization of the differentiated continuum equations) need not agree exactly on a given mesh.

\begin{table}[ht]
 \centering
 \caption{Octagon diagnostics. $N$ is the subdivision count along each sector edge. The right column uses $t=2\pi/256$. No entry is a rigorous eigenvalue enclosure.}\label{tab:mesh}
 \begin{tabular}{rrrrr}\toprule
 $N$ & $\epsilon$ & $c$ & Poisson $d_4$ & from twisted root\\\midrule
 24 & 0 & 0.118568 & $-0.014929$ & $-0.015000$\\
 24 & 0.02 & 0.118569 & $-0.014937$ & $-0.015008$\\
 48 & 0 & 0.114587 & $-0.014137$ & $-0.014167$\\
 48 & 0.02 & 0.114587 & $-0.014144$ & $-0.014174$\\
 80 & 0 & 0.113400 & $-0.013917$ & $-0.013930$\\
 80 & 0.02 & 0.113400 & $-0.013924$ & $-0.013937$\\\bottomrule
 \end{tabular}
\end{table}

For the hyperbolic geometry with $N=24$, the ground roots at cover degree 32 were approximately $0.00455$, $0.01794$ and $0.54352$ for deck indices $1$, $2$ and $16$. Index one was smallest among the nontrivial indices tested, which exhaust the deck characters up to conjugation at that degree. This is a check of branch ordering in a discretization, not a continuum certification that 32 sheets suffice; it does not exhaust excited bands. The Poisson estimates for the two metrics differ by about $7.1\times10^{-6}$ at $N=80$, less than the change of about $2.2\times10^{-4}$ from $N=48$ to $80$ for either metric. The table does not resolve a continuum difference between them. The proof of selection is Theorem~\ref{th:cover}.
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/octagon.pdf}
\caption{Discrete octagon diagnostics, $a=1$. Left: the lowest root of the scalar pencil for each nontrivial deck index up to conjugacy ($n=32$, $N=24$, hyperbolic base); the vertical axis is logarithmic. Right: rows are $N/\epsilon$; the open circle is the signed Poisson estimate and the bar is $(\lambda(t)-ct^2)/t^4$ at $t=2\pi/256$. Both are scaled by $10^3$. The connectors pair estimates on the same mesh, not error bounds. Neither panel certifies continuum firstness or accuracy.}\label{fig:octagon}
\end{figure}

\FloatBarrier
The distinction between the two minimizations is made on prescribed curved manifolds. Neither the calculations nor the ideal estimate assert a Euclidean plasma realization or describe what weak limits of ideal transports can reach. With Hodge resistivity, $B_t=C(u\times B)-\eta C^2 B$. For $u=0$ and $B(0)=X_n$, the solution is $B(t)=e^{-\eta t/a^2}X_n$. Its decay rate $\eta/a^2$ is independent of the cover degree.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, and critique. Astra Max was the recorded configuration for part of the research. Astra 6.2 assisted with manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\FloatBarrier


\begin{thebibliography}{99}\footnotesize\raggedright\setlength{\itemsep}{1.8pt}\setlength{\parsep}{0pt}
\bibitem{AMP} T.~Andreussi, P.~J. Morrison and F.~Pegoraro, \emph{Hamiltonian magnetohydrodynamics: Lagrangian, Eulerian, and dynamically accessible stability---Examples with translation symmetry}, \href{https://doi.org/10.1063/1.4964900}{Phys. Plasmas \textbf{23}, 102112 (2016)}, Sect.~II.C.
\bibitem{BGS} W.~Ballmann, M.~Gromov and V.~Schroeder, \emph{Manifolds of Nonpositive Curvature}, \href{https://doi.org/10.1007/978-1-4684-9159-3}{Progress in Mathematics 61}, Birkh\"auser, 1985.
\bibitem{Bar} C.~B\"ar, \emph{The curl operator on odd-dimensional manifolds}, \href{https://arxiv.org/abs/1702.02044}{arXiv:1702.02044}.
\bibitem{ChF} A.~Chanda and S.~R. Fenley, \emph{New classes of quasigeodesic Anosov flows in 3-manifolds}, \href{https://doi.org/10.1017/etds.2024.89}{Ergodic Theory Dynam. Systems 45 (2025), 2095--2131}.
\bibitem{CG} A.~Chern and O.~Gross, \emph{Force-free fields are conformally geodesic}, \href{https://arxiv.org/abs/2312.05252}{arXiv:2312.05252}.
\bibitem{CL} C.~Chicone and Y.~Latushkin, \emph{The geodesic flow generates a fast dynamo: an elementary proof}, \href{https://doi.org/10.1090/S0002-9939-97-04187-7}{Proc. Amer. Math. Soc. 125 (1997)}.
\bibitem{COV} C.~Conca, R.~Orive and M.~Vanninathan, \emph{On Burnett coefficients in periodic media}, \href{https://doi.org/10.1063/1.2179048}{J. Math. Phys. 47 (2006)}.
\bibitem{CF} C.~B. Croke and A.~Fathi, \emph{An inequality between energy and intersection}, \href{https://doi.org/10.1112/blms/22.5.489}{Bull. London Math. Soc. 22 (1990), 489--494}.
\bibitem{FH} M.~H. Freedman and Z.-X.~He, \emph{Divergence-free fields: energy and asymptotic crossing number}, \href{https://doi.org/10.2307/2944336}{Ann. of Math. 134 (1991), 189--229}.
\bibitem{Gerner} W.~Gerner, \emph{Existence and characterisation of magnetic energy minimisers on oriented, compact Riemannian 3-manifolds with boundary in arbitrary helicity classes}, \href{https://doi.org/10.1007/s10455-020-09727-4}{Ann. Global Anal. Geom. 58 (2020), 267--285}.
\bibitem{GK} R.~Ghrist and R.~Komendarczyk, \emph{Overtwisted energy-minimizing curl eigenfields}, \href{https://arxiv.org/abs/math/0411319}{arXiv:math/0411319}.
\bibitem{Gromov} M.~Gromov, \emph{Foliated Plateau problem, part II: Harmonic maps of foliations}, \href{https://www.ihes.fr/~gromov/wp-content/uploads/2018/08/875.pdf}{Geom. Funct. Anal. 1 (1991), 253--320}.
\bibitem{HP} P.~Heslin and S.~C. Preston, \emph{Exact non-stationary solutions of the Euler equations in two and three dimensions}, \href{https://arxiv.org/abs/2602.13929v2}{arXiv:2602.13929v2}.
\bibitem{Hopf} E.~Hopf, \emph{Statistik der geod\"atischen Linien in Mannigfaltigkeiten negativer Kr\"ummung}, Ber. Verh. S\"achs. Akad. Wiss. Leipzig, Math.-Phys. Kl. 91 (1939), 261--304.
\bibitem{Jammes} P.~Jammes, \emph{Petites valeurs propres des fibr\'es principaux en tores}, \href{https://arxiv.org/pdf/math/0404536}{arXiv:math/0404536}, pp.~14--15.
\bibitem{Knieper} G.~Knieper, \emph{Volume growth, entropy and the geodesic stretch}, \href{https://www.cmat.edu.uy/~lessa/rotation/bibliography/Kneiper.pdf}{Math. Res. Lett. 2 (1995), 39--58}.
\bibitem{tight} R.~Komendarczyk, \emph{Tight Beltrami fields with symmetry}, \href{https://arxiv.org/abs/math/0612334}{arXiv:math/0612334}, Thm.~3.4.
\bibitem{weak} R.~Komendarczyk, \emph{On Woltjer's force free minimizers and Moffatt's magnetic relaxation}, \href{https://arxiv.org/abs/2001.04616}{arXiv:2001.04616}.
\bibitem{KS} M.~Kotani and T.~Sunada, \emph{Albanese maps and off diagonal long time asymptotics for the heat kernel}, \href{https://doi.org/10.1007/s002200050033}{Comm. Math. Phys. 209 (2000), 633--670}.
\bibitem{MT} S.~Mu\~noz-Thon, \emph{Heat propagation on abelian covers of principal bundles}, \href{https://arxiv.org/abs/2608.08930}{arXiv:2608.08930}, Sect.~3.1.
\bibitem{PSU} G.~P. Paternain, M.~Salo and G.~Uhlmann, \emph{Invariant distributions, Beurling transforms and tensor tomography in higher dimensions}, \href{https://arxiv.org/abs/1404.7009}{arXiv:1404.7009}.
\bibitem{PS} D.~Peralta-Salas and R.~Slobodeanu, \emph{Energy minimizing Beltrami fields on Sasakian 3-manifolds}, \href{https://arxiv.org/abs/1806.01164}{arXiv:1806.01164}.
\bibitem{Woltjer} L.~Woltjer, \emph{A theorem on force-free magnetic fields}, \href{https://doi.org/10.1073/pnas.44.6.489}{Proc. Natl. Acad. Sci. USA 44 (1958), 489--491}.
\end{thebibliography}
\end{document}